\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\inv}{\mathrm{inv}}
\newcommand{\law}{\mathrm{law}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dv}{div}

\title{What Training with SIGReg Bounds in an Encoder,\\and What It Does Not}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
LeJEPA trains an encoder with two terms: views of one input should have nearby embeddings, and the embeddings should look like a standard normal sample (SIGReg). For one-dimensional data and small augmentation noise it is known that a smooth stationary encoder has slope at most $4/(\eta p(x))$ at $x$, where $p$ is the density of the data and $\eta$ the strength of invariance relative to SIGReg. We study higher dimension and finitely many views. In input dimension at least 2 the density at an input does not bound the slope in this way: for a family of data laws the slope of best encoders stays the same while the density at the input tends to infinity. The volume of the Jacobian of stationary encoders in dimension 2 can tend to infinity while the density at the input stays between two positive constants. For small augmentation noise, averages over the data are bounded for every density. The mean squared slope at a given value of an embedding coordinate has an exact formula in terms of the embeddings and $\eta$, which lowers the constant 4 in dimension one to $0.761$, and the mean log-volume for embedding dimension $d$ equal to the data dimension is at most $\frac d2\log(1.85/\eta)$, also at stationary points of this small-noise loss for networks with a linear last layer without weight decay. For finitely many views we give an exact formula for the distance of an embedding from the mean of its other views. If every view shows which input it comes from and the SIGReg weight is small enough, every stationary encoder gives all views of an input the same embedding. The proofs give a one-line test that can show that a training run with a linear last layer has not converged.
\end{abstract}

\section{Introduction}

LeJEPA \cite{lejepa} trains an encoder $f$ such that views of one input get nearby embeddings, while a normality test on the embeddings of a batch, SIGReg, prevents a constant encoder. If the embeddings were exactly normal and $f$ invertible, the volume $|\det Df(x)|$ would be proportional to the density of the data at $x$, up to the normal density at $f(x)$. This is the idea behind the use of the log-volume as a density score. In \cite{volume} it is shown that the trained compromise can reverse the order: for one-dimensional data, in the limit of small augmentation noise, the slope of a smooth stationary encoder is at most $4/(\eta p(x))$, so the encoder is flat where data are dense. Pointwise bounds on the volume in higher dimension and bounds for finitely many views are left open there. We give answers to parts of both questions.

\paragraph{Results.} Precise statements are in Sections \ref{sec:small} and \ref{sec:finite}.
\begin{itemize}
\item \emph{No pointwise bound of the same kind in dimension 2 or more.} The slope of best encoders can stay the same while the density at the input tends to infinity (Theorem \ref{thm:slope}). The volume of stationary encoders in dimension 2 can tend to infinity while the density at the input stays between two positive constants (Theorem \ref{thm:volume}). We do not know whether the volume can be large where the density is very high.
\item \emph{Averages over the data are bounded, whatever the density.} For small augmentation noise, the mean squared slope of a stationary encoder at a given value of an embedding coordinate can be computed from the embeddings and $\eta$ alone (Theorem \ref{thm:level}). In dimension one this lowers the constant 4 to $0.761$. The mean log-volume is at most $\frac d2\log(1.85/\eta)$, also for networks with a linear last layer without weight decay (Theorem \ref{thm:mean}).
\item \emph{Finitely many views.} The distance of an embedding from the mean of its other views is given by an explicit formula and is at most of the order of the SIGReg weight (Theorem \ref{thm:disp}). If views of different inputs never coincide and the weight is small enough, \emph{every} stationary encoder gives all views of an input the same embedding (Theorem \ref{thm:small}). In the code of \cite{lejepa}, which multiplies the test by the batch size, these weights are far below those in use.
\item \emph{A test for training runs.} With a linear last layer, the derivative of the loss under a rescaling of the embeddings has mean 0 at every stationary point (Section \ref{sec:test}).
\end{itemize}

\paragraph{Previous work.} The following is from \cite{volume}: the loss for small noise with finite batch size, the bound in dimension one with the constant $4(1-1/(2B))$ for batches of size $B$ and its form with $\min(F,1-F)$, the existence of minimizers in dimension one (our proof in Theorem \ref{thm:slope} follows it), the condition under which they are not constant ($\eta<4(\kappa C-C')$ for standard normal data, in the notation below), collapse for large $\eta$ by a Poincar\'e inequality, the fact that an exactly normal embedding is not stationary for $B=\infty$, the invariance under a change of units, and the remark that in higher dimension the same argument bounds only averages of the flux through a surface, and the fact that the loss for two views leads to an integral equation without derivatives, which Theorem \ref{thm:disp} makes explicit for $V$ views. Theorem \ref{thm:level} makes this remark exact, and the improved constant comes from a cancellation of pairs in its proof. For the best encoder and views that never coincide between inputs, no small weight is needed in the last result if no input occurs twice in a batch \cite{weight}. Theorem \ref{thm:small} concerns all stationary encoders.

\section{Setting}\label{sec:setting}

Let $\theta$ be uniform on the unit sphere of $\R^d$, $w(t)=g(t)=e^{-t^2/2}$, and $\kappa=1-1/B$ with the batch size $B\ge2$ ($\kappa=1$ for $B=\infty$). For a law $\mu$ on $\R^d$ with characteristic function $\varphi$ let
\begin{equation}\label{eq:T}
T(\mu)=\E_\theta\,2\int_0^\infty w(t)\bigl(\kappa|\varphi(t\theta)|^2-2g(t)\re\varphi(t\theta)+g(t)^2+1-\kappa\bigr)\dd t .
\end{equation}
This is the expected value of the normality test of \cite{lejepa} for a batch of $B$ independent embeddings, without the factor batch size of the code. For small augmentation noise of variance $\sigma^2$ and two views the loss, divided by the SIGReg weight $\lambda$, becomes \cite{volume}
\begin{equation}\label{eq:J}
J(f)=\frac\eta{2d}\,\E|Df(X)|^2+T(\law f(X)),\qquad\eta=\frac{(1-\lambda)\sigma^2}\lambda,
\end{equation}
where $X$ has the density $p$ on $\R^D$ and $|\cdot|$ is the Frobenius norm. For $V$ views replace $\eta$ by $2(V-1)\eta/V$, and if the code multiplies the test by $B$, divide $\eta$ by $B$. We assume that $p>0$ is smooth and $\E|Df|^2<\infty$.

\begin{definition}
An encoder is \emph{stationary} if the first variation of the loss vanishes for all bounded Lipschitz test maps with compact support.
\end{definition}
So stationarity refers to all maps and not to a network, except where networks are named.

\paragraph{The force.} Put
\begin{align*}
K(a)&=\int_0^\infty t\,w\sin(ta)\dd t=\sqrt{\tfrac\pi2}\,a\,e^{-a^2/2},\\
H(b)&=\int_0^\infty t\,w\,g\sin(tb)\dd t=\tfrac{\sqrt\pi}4\,b\,e^{-b^2/4},\\
k(r)&=\E[\theta_1K(r\theta_1)],\qquad h(r)=\E[\theta_1H(r\theta_1)].
\end{align*}

\begin{lemma}\label{lem:force}
The derivative of $T$ along $f+\varepsilon\psi$ at $\varepsilon=0$, for bounded $\psi$, is $\E[G(f(X))\cdot\psi(X)]$ with
\begin{equation}\label{eq:G}
G(z)=4\kappa\,\E_Y\,k(|z-f(Y)|)\,\frac{f(Y)-z}{|z-f(Y)|}+4h(|z|)\,\frac z{|z|},
\end{equation}
where $Y$ is an independent copy of $X$ and terms with a zero denominator are 0.
\end{lemma}
\begin{proof}
$T$ depends on $f$ through bounded functions, so we may differentiate under the integral. We have $|\varphi(t\theta)|^2=\E\cos(t\theta\cdot(f(X)-f(Y)))$ and $\re\varphi(t\theta)=\E\cos(t\theta\cdot f(X))$. By the symmetry between $X$ and $Y$ the derivative is $\E[G(f)\cdot\psi]$ with
\begin{equation}\label{eq:Gtheta}
G(z)=4\,\E_\theta\,\theta\bigl[H(\theta\cdot z)-\kappa\,\E_YK(\theta\cdot(z-f(Y)))\bigr].
\end{equation}
By rotation invariance $\E_\theta\,\theta K(\theta\cdot z)=k(|z|)z/|z|$, and the same holds for $H$ and $h$.
\end{proof}

Both $k$ and $h$ are nonnegative on $[0,\infty)$. Let
\begin{gather*}
K^*=\max_rk(r),\qquad m_d=\max_rr\,k(r),\\
C=\int_0^\infty t^2w\dd t=\sqrt{\tfrac\pi2}=1.2533,\qquad C'=\int_0^\infty t^2wg\dd t=\tfrac{\sqrt\pi}4=0.4431 .
\end{gather*}
As $H(\sqrt2a)=K(a)/2$, we have $\max h=K^*/2$, so $|G|\le(4\kappa+2)K^*$. Some values are in Table \ref{tab:const}. A stationary $f$ satisfies, in the weak sense,
\begin{equation}\label{eq:EL}
\frac\eta d\,\dv(p\nabla f_i)=p\,G_i(f),\qquad i=1,\dots,d.
\end{equation}

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
$d$ & 1 & 2 & 16 & 128\\
\midrule
$\sqrt d\,K^*$ & 0.760 & 0.631 & 0.500 & 0.485\\
$m_d$ & 0.922 & 0.661 & 0.494 & 0.484\\
\bottomrule
\end{tabular}
\caption{Constants of the force, computed numerically. For $d=1$, $K^*=\sqrt{\pi/(2e)}$.}
\label{tab:const}
\end{table}

\begin{remark}\label{rem:nodes}
The codes use 17 nodes on $[-5,5]$ or on $[0,3]$ in place of the integral over $t$. In the four dimensions of Table \ref{tab:const} this changes $K^*$ by at most $0.015$, and $m_d$ as well if only distances $r\le10$ are considered. At larger distances the sums over nodes are periodic in dimension one: $h$ can be negative, and for $d\le2$ the function $rk(r)$ is unbounded. The bounds with $m_d$ and the sign of the term with $h$ in Theorem \ref{thm:level} are therefore stated for the integral. For the nodes, the bounds with $m_d$ also need distances between embeddings of at most 10, and wherever the sign of $h$ is used the embeddings must have norm at most 5.
\end{remark}

\section{Small augmentation noise}\label{sec:small}

\subsection{No bound by the density at the input}

\begin{theorem}[Slope]\label{thm:slope}
Let $D\ge2$, $d\ge1$ and $p(x)=p_1(x_1)q(y)$ with $y=(x_2,\dots,x_D)$ and smooth positive densities $p_1$, $q$ that satisfy Poincar\'e inequalities. Let $\Lambda_q$ be a constant with $\Lambda_q\Var_q\phi\le\E_q|\nabla\phi|^2$ for all $\phi$.
\begin{enumerate}
\item[(a)] If $\eta\Lambda_q>4(\kappa C+C')$, the minimizers of $J$ are exactly the maps $x\mapsto F(x_1)$, where $F$ minimizes the problem \eqref{eq:J} for $p_1$ on $\R$. A minimizer exists.
\item[(b)] Let $p_1$ be standard normal, $0<\eta<4(\kappa C-C')$, and $q$ the normal density with mean 0 and covariance $\varepsilon^2I$. Then $F$ is not constant. As $\varepsilon\to0$ the density $p(a,0)$ tends to infinity for every $a$, while $\eta$ and the slope $|\nabla f(a,0)|=|F'(a)|$ do not change, and $F'(a)\ne0$ for some $a$.
\end{enumerate}
\end{theorem}

So there is no bound of the form $\eta|\nabla f(x)|^2\le\Phi_0(\eta\,p(x)^{2/D})$ with $\Phi_0(s)\to0$ as $s\to\infty$. This is the general form that does not depend on the units of $x$: under $x\mapsto cx$ the quantities $\eta p^{2/D}$ and $\eta|\nabla f|^2$ do not change. For $D=d=1$ it holds with $\Phi_0(s)=16/s$ by \cite{volume}. For $D=1$ and every $d$, integrating \eqref{eq:EL} from $-\infty$ or from $\infty$ gives $\eta p|f'|\le d(2\kappa+1)K^*$, so it holds with the square of this constant divided by $s$. The encoder ignores $y$, so a density that is high because of $y$ does not matter to it. In this example $Df$ has rank at most 1, so for $d=D\ge2$ the volume is 0 at every input.

\begin{proof}
\emph{(a) Reduction to $x_1$.} For $f$ with finite $J$ put $\bar f(x_1)=\E[f\mid x_1]$ and $e=f-\bar f$. As $p$ is a product, $\partial_1\bar f=\E[\partial_1f\mid x_1]$, so $\E|\partial_1f|^2\ge\E|\bar f'|^2$, and $\E|D_yf|^2\ge\Lambda_q\E|e|^2$ by the Poincar\'e inequality for $q$. Let $f_s=\bar f+se$ and $M(s)=T(\law f_s)$. Then $M'(0)=\E[G(\bar f)\cdot e]=0$, since $\E[e\mid x_1]=0$. Let $\varphi_s$ be the characteristic function of $f_s$. From $|\varphi_s(t\theta)|^2=\E\cos(t\theta\cdot(f_s(X)-f_s(Y)))$ and $\E[(\theta\cdot(e(X)-e(Y)))^2]=2\E(\theta\cdot e)^2$ we get
\[
\partial_s^2|\varphi_s(t\theta)|^2\ge-2t^2\,\E(\theta\cdot e)^2,\qquad-2g\,\partial_s^2\re\varphi_s(t\theta)\ge-2g\,t^2\,\E(\theta\cdot e)^2 .
\]
With $\E_\theta(\theta\cdot e)^2=|e|^2/d$ this gives $M''\ge-\frac4d(\kappa C+C')\E|e|^2$. Hence
\[
J(f)-J(\bar f)\ge\frac1{2d}\bigl(\eta\Lambda_q-4(\kappa C+C')\bigr)\E|e|^2,
\]
which is positive unless $e=0$. For a map of $x_1$ alone, $J$ is the functional for $p_1$.

\emph{Existence for $p_1$.} Let $F_n$ be a minimizing sequence, $c_n=\E F_n$ and $e_n=F_n-c_n$. By the Poincar\'e inequality $e_n$ is bounded in $H^1(p_1)$, so along a subsequence it converges almost everywhere to some $e$, and the Dirichlet term is lower semicontinuous. If $c_n$ is bounded along a subsequence, we may assume $c_n\to c$, and $F=e+c$ is a minimizer. Suppose $|c_n|\to\infty$ with $c_n/|c_n|\to\omega$. For every $\theta$ with $\theta\cdot\omega\ne0$ the term $\int wg\re(e^{it\theta\cdot c_n}\varphi_{e_n}(t\theta))\dd t$ tends to 0, by the Riemann--Lebesgue lemma and since $\varphi_{e_n}\to\varphi_e$ pointwise and boundedly. So
\[
\lim_nT(\law F_n)=\E_\theta\,2\int_0^\infty w\,(\kappa|\varphi_e|^2+g^2+1-\kappa)\dd t .
\]
For $c\in\R^d$ put $I(c)=\E_\theta\int_0^\infty wg\re(e^{it\theta\cdot c}\varphi_e(t\theta))\dd t$. The mean of $I(c)$ over $c$ with the law $N(0,s^2I)$ is $\E_\theta\int wg\,e^{-s^2t^2/2}\re\varphi_e(t\theta)\dd t$, and multiplied by $s$ it tends to $\sqrt{\pi/2}>0$ as $s\to\infty$. So $I(c)>0$ for some $c$, and $e+c$ has a smaller value of $J$ than the limit along the sequence, a contradiction. The minimizer is stationary, and it is smooth because $\frac\eta d(p_1F')'=p_1G(F)$ with $G$ smooth and bounded.

\emph{(b)} The normal density $q$ has $\Lambda_q=1/\varepsilon^2$, so (a) applies for small $\varepsilon$. For $F(x_1)=bx_1e_1$ with the unit vector $e_1$, expansion at $b=0$ gives
\[
J(F)-J(0)=b^2\Bigl[\frac\eta{2d}-\frac2d(\kappa C-C')\Bigr]+O(b^4)<0
\]
for small $b$. Among the constants, 0 is the best one, since $|\varphi|=1$ and $\re\varphi\le1$. So a minimizer $F$ is not constant, and the problem for $p_1$ does not contain $\varepsilon$. Finally $p(a,0)=p_1(a)(2\pi\varepsilon^2)^{-(D-1)/2}$.
\end{proof}

\begin{theorem}[Volume]\label{thm:volume}
Let $D=d=2$ and $B=\infty$. There are $\eta,c>0$ and smooth positive densities $p_R$ on $\R^2$, for $R\to0$, with covariance $s_R^2I$, such that $p_R(0)$ and $s_R$ lie between positive constants, and smooth stationary encoders $f_R$ with
\[
|\det Df_R(0)|\ge\frac c{R^2}.
\]
\end{theorem}

The encoder $f_R$ minimizes $J$ among all maps with the symmetries of the square. We do not know whether it minimizes $J$ among all maps. So $\eta^2p\,|\det Df|\le\mathrm{const}$, which would be the analogue of the bound for $D=1$, fails for stationary encoders. A bound at inputs whose density is very high is not excluded.

The idea is that a small disc around 0 is joined to the four quadrants of the plane, where most of the mass is, and that little mass lies near the axes. The encoder sends the quadrants to four separate points, and since changes of $f$ in the disc cost little in total, it passes between these points on the scale $R$ of the disc.

\begin{proof}
Constants do not depend on $R$. They are chosen in the order $b,\alpha,r_0,\eta,P_0,R$, each depending on the earlier ones: $b,\alpha$ small, $r_0$ and $\eta$ large, $P_0$ and $R$ small.

\emph{Density.} In polar coordinates let $a(\theta)$ be smooth with the symmetries of the square, equal to 1 at angles at least $\alpha$ away from the axes, equal to $R^2$ within $\alpha/2$ of an axis, and monotone in between. Let $\ell=RP_0$ and let $\chi(r)$ be smooth and decreasing, 1 for $r\le R$ and 0 for $r\ge R+\ell$. Put
\[
\omega=\chi P_0+(1-\chi)\,a(\theta)\,\frac{e^{-r}}r,\qquad p=\frac\omega Z .
\]
Then $Z$ lies between positive constants, and so do $p(0)=P_0/Z$ and the variances. By symmetry the covariance is a multiple of $I$.

\emph{Existence.} Let $\Gamma$ be the symmetry group of the square with 8 elements, and call $f$ equivariant if $f(\gamma x)=\gamma f(x)$ for $\gamma\in\Gamma$. Equivariant maps have mean 0 on discs around 0, so a minimizing sequence among them is bounded in $H^1$ of every disc and converges almost everywhere along a subsequence. Then $T$ converges, and the Dirichlet term is lower semicontinuous, so an equivariant minimizer $f=(f_1,f_2)$ exists. As $J$ is invariant under $f\mapsto\gamma^{-1}f(\gamma\,\cdot)$, its derivative at $f$ in a direction $\psi$ equals the derivative in the average of $\psi$ over the group, which is equivariant. Hence $f$ is stationary, and smooth by elliptic regularity. The component $f_1$ is odd in $x_1$ and even in $x_2$. Replacing $f_i$ by $\sgn(x_i)|f_i|$ keeps the Dirichlet term, the equivariance, and the law of $f$, since a law that is invariant under both changes of sign is determined by the law of $(|f_1|,|f_2|)$. So we may assume $f_1\ge0$ for $x_1>0$, and this minimizer is stationary and smooth for the same reasons.

\emph{An upper bound for $J(f)$.} Let $T_4(b)$ be the value of $T$ for four equal atoms at $(\pm b,\pm b)$, and $\delta_0$ the unit mass at 0. By the expansion in the proof of Theorem \ref{thm:slope} (b), and since $C>C'$, we have $\Delta:=T(\delta_0)-T_4(b)>0$ for some small $b$. Let $S(\theta)$ be $\sgn x_1$, except within the angle $\alpha/2$ of the $x_2$-axis, where it is smooth and odd in $x_1$, and let $S'$ be its mirror image under $x_1\leftrightarrow x_2$. The map $b\min(r/R,1)(S,S')$ is equivariant. Its Dirichlet integral with the weight $\omega$ is at most $\mathrm{const}\cdot(P_0+P_0^2+R)$:
\begin{itemize}
\item for $r<R$ the weight is $P_0$, the gradient is of order $1/R$ and the area of order $R^2$;
\item for $R<r<R+\ell$ the gradient is of order $1/R$ and lives at angles where the weight is at most $P_0+R^2/r\le P_0+R$, on an area of order $R\ell=R^2P_0$;
\item for $r>R+\ell$ the gradient is of order $1/r$ and the weight at these angles is at most $R^2e^{-r}/r$, which gives at most $\mathrm{const}\cdot R^2\int_R^\infty r^{-2}\dd r=\mathrm{const}\cdot R$.
\end{itemize}
The map takes values outside the four points only on a set of mass at most $\mathrm{const}\cdot(R+R^2)$. So $J(f)\le T(\delta_0)-\Delta/2$ if $\eta P_0$ is small and then $R$ is small.

\emph{Size of $f$.} In particular $\E|Df|^2\le\mathrm{const}/\eta$. By symmetry $\varphi_f$ is real, so
\[
T(\delta_0)-T(\law f)=\E_\theta\,2\int w(1-\varphi_f)(1+\varphi_f-2g)\dd t\le4\,\E_\theta\int w(1-\varphi_f)\dd t\le5.1\,\E\min(2,|f|^2).
\]
Hence $\E\min(2,|f|^2)\ge m_0:=\Delta/10.2$. Let $\mathcal K$ be the set of all $x$ with $R+\ell<r<r_0$ and angle at least $\alpha$ away from the axes. Its complement has mass at most $m_0/4$ for $\alpha$ small, $r_0$ large and $R$ small. So $\E[|f|^2;\mathcal K]\ge m_0/2$, and by the reflection $x_1\leftrightarrow x_2$ we have $\E[f_1^2;\mathcal K]\ge m_0/4$. In the first quadrant $\mathcal K$ has the density $e^{-r}\dd r\dd\theta/Z$ on a rectangle in $(r,\theta)$, and since $|\nabla f|^2\ge|\partial_rf|^2+r_0^{-2}|\partial_\theta f|^2$ there, it has a Poincar\'e constant bounded below in terms of $\alpha$ and $r_0$. So the variance of $f_1$ on this part is at most $\mathrm{const}/\eta$, and since $f_1\ge0$ there, its mean is at least $(m_0/8)^{1/2}$ for $\eta$ large.

\emph{Down to $r=R$.} For $R<r<r_0$ and angles at least $\alpha$ away from the axes, the Cauchy--Schwarz inequality gives
\[
|f_1(R,\theta)-f_1(r,\theta)|^2\le\int_R^{r_0}\omega\,|\partial_rf_1|^2\,r\dd r\cdot\int_R^{r_0}\frac{\dd r}{r\,\omega}.
\]
The last integral is at most $\ell/(RP_0)+e^{r_0}=1+e^{r_0}$, since $\omega\ge P_0$ for $R\le r\le R+\ell$ and $r\omega=e^{-r}$ for $r\ge R+\ell$. We average over $r$ and $\theta$ in the first quadrant and obtain $\int_\alpha^{\pi/2-\alpha}f_1(R,\theta)\dd\theta\ge c_1>0$ for $\eta$ large.

\emph{Inside $r<R$.} There the density is constant, so $\Delta f_1=\frac2\eta G_1(f)$ by \eqref{eq:EL}, and this is at most $16/\eta$ in absolute value. Green's formula in the disc gives
\[
\partial_1f_1(0)=\frac1{\pi R}\int_0^{2\pi}f_1(R,\theta)\cos\theta\dd\theta-\frac1{2\pi}\int_{r<R}\Bigl(\frac1r-\frac r{R^2}\Bigr)\cos\theta\,\Delta f_1\dd x .
\]
As $f_1\cos\theta\ge0$ on the circle, the first term is at least $c_2/R$ with $c_2>0$, and the second is at most $16R/\eta$ in absolute value. So $\partial_1f_1(0)\ge c_2/(2R)$ for small $R$. The matrix $Df(0)$ commutes with $\Gamma$, so it is a multiple of $I$, and $\det Df(0)\ge c_2^2/(4R^2)$.
\end{proof}

\subsection{Averages}

\begin{theorem}[Mean over a level]\label{thm:level}
Let $D,d\ge1$, let $f$ be stationary, $v$ a unit vector and $f_v=v\cdot f$ with distribution function $F$. For real $s$ put
\[
\Phi(s)=-\E[v\cdot G(f(X));\,f_v(X)>s].
\]
If $f_v$ has a density $\varrho$, then for almost every $s$ with $\varrho(s)>0$
\begin{equation}\label{eq:level}
\E\bigl[|\nabla f_v|^2\,\big|\,f_v=s\bigr]=\frac d\eta\,\frac{\Phi(s)}{\varrho(s)}\le\frac{4d\kappa K^*}\eta\,\frac{F(s)(1-F(s))}{\varrho(s)}.
\end{equation}
For $D=d=1$ and every $x$ this gives
\begin{equation}\label{eq:one}
\eta\,p(x)\,|f'(x)|\le\kappa\sqrt{\frac\pi{2e}}=0.7602\,\kappa .
\end{equation}
\end{theorem}

The expression in the middle of \eqref{eq:level} needs the embeddings only, no Jacobian and no density of the data. We do not know the best constant in \eqref{eq:one}.

\begin{proof}
Let $z_n(x)=\min(1,(2-|x|/n)_+)$ and let $c$ be a bounded Lipschitz function. The test map $z_n\,c(f_v)\,v$ is allowed after a mollification, and gives
\[
\frac\eta d\,\E[z_n\,c'(f_v)|\nabla f_v|^2]+\frac\eta d\,\E[c(f_v)\nabla z_n\cdot\nabla f_v]=-\E[z_n\,c(f_v)\,v\cdot G(f)].
\]
The second term is at most $\mathrm{const}\cdot n^{-1}(\E|\nabla f_v|^2)^{1/2}$ in absolute value. So
\begin{equation}\label{eq:c}
\frac\eta d\,\E[c'(f_v)|\nabla f_v|^2]=-\E[c(f_v)\,v\cdot G(f)].
\end{equation}
With $c=1$ we get $\E[v\cdot G(f)]=0$. With $c(s)=\int_{-\infty}^s1_A$ for a bounded interval $A$, Fubini's theorem gives $\frac\eta d\E[|\nabla f_v|^2;f_v\in A]=\int_A\Phi(s)\dd s$, which is the equation in \eqref{eq:level}.

For the bound insert \eqref{eq:G}. The pairs with $f_v(X)>s$ and $f_v(Y)>s$ cancel, since the term is odd under $X\leftrightarrow Y$. So
\[
\Phi(s)=4\kappa\,\E\Bigl[k(|f(X)-f(Y)|)\,\frac{v\cdot(f(X)-f(Y))}{|f(X)-f(Y)|};\,f_v(X)>s\ge f_v(Y)\Bigr]-4\,\E\Bigl[h(|f|)\frac{f_v}{|f|};\,f_v>s\Bigr].
\]
The first term is at most $4\kappa K^*F(s)(1-F(s))$. For $s\ge0$ the second one, with its sign, is at most 0. For $s<0$ we use that $\E[h(|f|)f_v/|f|]=0$, which follows from $\E[v\cdot G(f)]=0$, because the term with $k$ in \eqref{eq:G} has mean 0 by symmetry. So the second term equals $4\E[h(|f|)f_v/|f|;f_v\le s]\le0$.

Let $D=d=1$ and $f'(x)\ne0$. Then $f$ is a diffeomorphism near $x$, and the measure $A\mapsto\E[f'^2;f\in A]$ has near $s=f(x)$ a density of at least $p(y)|f'(y)|$ at the point $f(y)$ for $y$ near $x$. By the argument above its density is $\Phi/\eta\le4\kappa K^*F(1-F)/\eta\le\kappa K^*/\eta$, and $K^*=\max K=\sqrt{\pi/(2e)}$. This holds for almost every $y$ near $x$, and by continuity at $x$.
\end{proof}

\begin{remark}
For a standard normal $f_v$ the factor $F(1-F)/\varrho$ in \eqref{eq:level} is at most $\sqrt{2\pi}/4=0.627$, its value at $s=0$. Indeed for $s\ge0$ its derivative is $-R/\varrho$ with $R(s)=(2F-1)\varrho-sF(1-F)$. This function vanishes at 0 and at $\infty$. Its derivative $2\varrho^2-F(1-F)$ is positive at 0 and tends to 0, and has itself the derivative $\varrho(2F-1-4s\varrho)$, which is first negative and then positive. So $R'$ changes its sign once, from plus to minus, and $R\ge0$. This gives the size of the bound for embeddings close to normal. An exactly normal embedding is never stationary: for a standard normal law of $f(X)$ we have $\E_Y\sin(t\theta\cdot(z-f(Y)))=g(t)\sin(t\theta\cdot z)$, so \eqref{eq:Gtheta} gives $G(z)=\frac4Bh(|z|)z/|z|$ and $\Phi(s)\le0$ for all $v$ and $s$, as in the proof above. By \eqref{eq:level} then $Df=0$, a contradiction.
\end{remark}

\begin{theorem}[Mean over the data]\label{thm:mean}
Let $\E|f|<\infty$ and let the derivative of $J$ at $f$ in the direction $f$ be 0. This holds for stationary points of a network with a linear last layer without weight decay. Then
\begin{equation}\label{eq:mean}
\E|Df|^2=-\frac d\eta\,\E[f\cdot G(f)]\le\frac{2d\kappa m_d}\eta,
\end{equation}
and for $D=d$
\[
\E\log|\det Df|\le\frac d2\log\frac{2\kappa m_d}\eta .
\]
\end{theorem}

In the dimensions of Table \ref{tab:const}, $2m_d$ lies between $0.96$ and $1.85$, and $2m_d\le1.85$ for every $d$, since $rk(r)=\E[r\theta_1K(r\theta_1)]\le\max_aaK(a)=m_1$. So a bound on the mean log-volume holds in every dimension, whatever the density, although no bound of the kind excluded in Theorem \ref{thm:volume} holds at single inputs.

\begin{proof}
The derivative of $s\mapsto J((1+s)f)$ at 0 is $\frac\eta d\E|Df|^2+\E[f\cdot G(f)]$. For a network with a linear last layer, with or without bias, it is a derivative with respect to the parameters. By \eqref{eq:G} and the symmetry between $X$ and $Y$, with $r=|f(X)-f(Y)|$,
\begin{equation}\label{eq:fG}
-\E[f\cdot G(f)]=2\kappa\,\E[r\,k(r)]-4\,\E[|f|\,h(|f|)]\le2\kappa m_d .
\end{equation}
By the inequality between the geometric and the arithmetic mean, $|\det Df|^{2/d}\le|Df|^2/d$. Take logarithms and use Jensen's inequality.
\end{proof}

\section{Finitely many views}\label{sec:finite}

Let $I$ be an input and $X_1,\dots,X_V$ its $V\ge2$ views, independent and identically distributed given $I$, and let a batch consist of $B$ independent inputs. Views of different inputs may coincide. With one normality test per view the loss is
\begin{equation}\label{eq:finiteloss}
(1-\lambda)\,\inv+\lambda m\,\frac1V\sum_vT(\law f(X_v)),\qquad\inv=\E\frac1{Vd}\sum_v\Bigl|f(X_v)-\frac1V\sum_{v'}f(X_{v'})\Bigr|^2,
\end{equation}
with $m=1$, or $m=B$ in the code of \cite{lejepa}. Put
\[
\varrho=\frac{m\lambda}{1-\lambda},\qquad(Pf)(x)=\E[f(X')\mid X=x],
\]
where $X'$ is another view of the same input. If every view shows which input it comes from, $Pf$ is the mean embedding of the input. In \cite{lejepa} the mean in $\inv$ is that of the global views, which is the same if there are no local views. The numbers below for the code are for $V$ global views.

\begin{theorem}[Distance to the other views]\label{thm:disp}
Let $\E|f|^2<\infty$ and let the first variation of \eqref{eq:finiteloss} vanish for all bounded test maps. Then for almost every view $x$
\begin{equation}\label{eq:disp}
f(x)-(Pf)(x)=-\frac{\varrho Vd}{2(V-1)}\,G(f(x)),\qquad|f(x)-(Pf)(x)|\le\varrho\,\frac V{V-1}\,d(2\kappa+1)K^* .
\end{equation}
The invariance term satisfies
\[
\inv=-\frac\varrho2\,\E[f\cdot G(f)]\le\varrho\kappa m_d,
\]
and this also holds at every stationary point of a network with a linear last layer without weight decay.
\end{theorem}

\begin{proof}
We have $\frac1V\sum_v|z_v-\bar z|^2=\frac1{2V^2}\sum_{v,v'}|z_v-z_{v'}|^2$, so $\inv=\frac{V-1}{2Vd}\,\E|f(X)-f(X')|^2$. As $(X,X')$ is exchangeable, $P$ is self-adjoint, and the first variation of $\inv$ is $\frac{2(V-1)}{Vd}\E[(f-Pf)\cdot\psi]$. In each view the $B$ embeddings are independent with the law of $f(X)$, so the penalty has the first variation $m\E[G(f)\cdot\psi]$ by Lemma \ref{lem:force}. This gives the formula, and $|G|\le(4\kappa+2)K^*$ the bound. The derivative of the loss in the direction $f$ is $2(1-\lambda)\inv+\lambda m\E[f\cdot G(f)]$. It is 0 for a network as stated, and for stationary $f$ as in the theorem by truncation, or directly from \eqref{eq:disp}. The bound follows from \eqref{eq:fG}.
\end{proof}

\begin{remark}\label{rem:example}
The order $\varrho$ cannot be improved in general, if the law of the views may depend on $\varrho$. Let $d=1$, and let two equally likely inputs show their own view, $a$ or $c$, with probability $1-\nu$ and a common view $b$ with probability $\nu$. Let $f(a)=-z$, $f(b)=0$, $f(c)=z$ with $z=0.38$. The formula \eqref{eq:disp} holds at $b$ by symmetry, and at $c$ (and $a$) if and only if
\[
\frac{2\nu z(V-1)}V=\varrho\Psi(\nu),\qquad\Psi(\nu)=4\Bigl[\kappa\Bigl(\frac{1-\nu}2K(2z)+\nu K(z)\Bigr)-H(z)\Bigr].
\]
As $\Psi(0)>0$ for every $B\ge2$, there is a solution $\nu\in(0,1)$ for every small $\varrho$, and $\nu\to0$ as $\varrho\to0$. The encoder is then stationary, and its displacement at $c$ is $\varrho V\Psi(\nu)/(2(V-1))$.
\end{remark}

Two independent standard normal embeddings are about $\sqrt{2d}$ apart. For large $d$ the bound on the displacement is below this only for $\varrho$ below about $(V-1)/V$. In the code with $B=256$ this means $\lambda<0.0019$ for $V=2$ and $\lambda<0.0033$ for $V=8$. For $\lambda=0.05$ the bound is empty. The equations hold for every weight.

\begin{theorem}[Small weights]\label{thm:small}
Let every view show which input it comes from. If
\begin{equation}\label{eq:small}
\varrho\,\frac{2V}{V-1}\,(\kappa C+C')<1,
\end{equation}
every encoder with $\E|f|^2<\infty$ that is stationary as in Theorem \ref{thm:disp} gives all views of an input the same embedding, almost surely.
\end{theorem}

\begin{proof}
By \eqref{eq:Gtheta}, $G$ is the gradient of
\[
z\mapsto4\,\E_\theta\int_0^\infty w\bigl[\kappa\,\E_Y\cos(t\theta\cdot(z-f(Y)))-g\cos(t\theta\cdot z)\bigr]\dd t,
\]
whose Hessian is at least $-\frac4d(\kappa C+C')I$, since $\E_\theta(\theta\cdot x)^2=|x|^2/d$. With $\gamma=\varrho Vd/(2(V-1))$ the condition \eqref{eq:small} says $\gamma\frac4d(\kappa C+C')<1$. So $z\mapsto z+\gamma G(z)$ is the gradient of a strictly convex function and hence injective. By Theorem \ref{thm:disp} almost every view $x$ of the input $I$ satisfies $f(x)+\gamma G(f(x))=\E[f(X)\mid I]$. The right side is the same for all views of $I$, and so is $f(x)$.
\end{proof}

The condition does not depend on the dimension. For every $B$ it holds for $\varrho<0.147$ if $V=2$ and for $\varrho<0.257$ if $V=8$. In the code with $B=256$ this is $\lambda<5.7\cdot10^{-4}$ and $\lambda<10^{-3}$. Without the factor batch size it is $\lambda<0.128$ and $\lambda<0.204$. For views that are shared between inputs the statement is false by Remark \ref{rem:example}. It also fails if the views are only exchangeable given the input: if all views of a batch element show the same random sign, the sign acts as a part of the input.

\section{A test for training runs}\label{sec:test}

Multiply the embeddings $z$ of a frozen encoder by a number $s$ and differentiate the training loss at $s=1$:
\begin{verbatim}
  s = torch.ones((), requires_grad=True)
  torch.autograd.grad(loss(s * z), s)
\end{verbatim}
If the last layer is linear and not decayed, the mean over batches is 0 at every stationary point of the expected loss, because the scaling is a move in the parameters. This is the identity behind Theorem \ref{thm:mean} and the second part of Theorem \ref{thm:disp}. The value should be compared with $2(1-\lambda)\inv$, the part that the normality test has to cancel. A value that is not small against this number shows that training has not converged. A value of 0 proves nothing. The test works for any number of views, and also if all views enter one normality test. It needs the same batch size, views and loss as in training. It is not valid if the output is normalized after the last layer, or if the last layer is frozen, normalized or shared with another loss.

With a penalty $\frac\beta2|A|^2$ on the last layer $A$ (including its bias, if that is decayed), as weight decay in SGD, the value is $-\beta|A|^2$ instead of 0. For AdamW with decay $\beta$ it is $-\beta\sum_iA_i^2(\sqrt{v_i}+\epsilon)$, if the running means are at their stationary values, with $v$ the bias-corrected running mean of the squared gradients and $\epsilon$ the small constant in the denominator. Table \ref{tab:test} shows a small network with 8 inputs, 16 hidden units and 4 outputs, two views, batches of 32 and the weight $0.02$, after 2500 steps. The step size decreases to 0 except in the row with a constant step. Small nonzero values are normal, since steps are noisy and training stops early. With a constant step $\gamma$ a single frozen encoder keeps fluctuating around stationarity. In a steady state only the mean over the training time is known: it is $\frac\gamma2\E|g|^2$ with the batch gradient $g$ of the last layer, since $\E|A|^2$ does not change. In the network of the table this is about $0.001$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccc}
\toprule
training & derivative (standard error) & expected & $2(1-\lambda)\inv$\\
\midrule
SGD, one test per view & $-0.0022$ (0.0007) & 0 & 0.089\\
SGD, one test on all views & $\phantom{-}0.0009$ (0.0015) & 0 & 0.107\\
SGD, weight decay $0.02$ & $-0.0498$ (0.0007) & $-0.0486$ & 0.065\\
SGD, constant step $0.3$ & $-0.0077$ (0.0007) & fluctuates & 0.087\\
AdamW, no weight decay & $\phantom{-}0.0015$ (0.0007) & 0 & 0.089\\
AdamW, weight decay $0.05$ & $-0.0022$ (0.0007) & $-0.0011$ & 0.087\\
SGD, output normalized over the batch & $\phantom{-}0.179$ (0.001) & test not valid & 0.143\\
\bottomrule
\end{tabular}
\caption{The rescaling test on a small network, one run for each row, mean over 1500 batches.}
\label{tab:test}
\end{table}

\section{Numerical checks}

The repository \url{https://github.com/ssenge/LAIF} contains three programs in the folder \texttt{laif/sigreg-slope-and-view-spread}. The first one computes the constants, compares the equation in \eqref{eq:level} for $D=d=1$ and the one in \eqref{eq:mean} with numerical minimizers for standard normal data and $\eta\in\{0.1,1,2.5\}$, and checks Remark \ref{rem:example} by exact enumeration of the loss. The largest value of $\eta p|f'|$ it finds is $0.27$, so \eqref{eq:one} may not be the best bound. The second one computes symmetric stationary maps for Theorem \ref{thm:volume} on a grid, where the density jumps at $r=R$ and the plane is cut at $r=14$. From $R=0.1$ to $R=0.0015$ the density at 0 stays between $2.2$ and $2.5\cdot10^{-4}$, while $\eta^2p(0)|\det Df(0)|$ grows from $0.06$ to $928$. The third one produces Table \ref{tab:test}.

\section{Scope}

Theorems \ref{thm:slope} to \ref{thm:level}, the formula for the displacement and Theorem \ref{thm:small} concern stationarity over all maps. For a network only the statements on $\E[f\cdot G(f)]$ remain: the mean squared slope, the mean log-volume and the invariance term. The results of Section \ref{sec:small} use the loss for small augmentation noise. The densities in Theorems \ref{thm:slope} and \ref{thm:volume} are built for the purpose. The theorems do not say how often the volume score fails on real data, for which \cite{volume} has experiments. If inputs show that a view is a local crop, or if all views enter one normality test, the formulas for finitely many views change. Masked prediction as in I-JEPA is not covered. No image encoder was trained.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}